\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,booktabs,xcolor}
\usepackage[a4paper,hmargin=29mm,top=28mm,bottom=28mm]{geometry}
\definecolor{refcolor}{RGB}{20,74,95}
\usepackage[colorlinks,linkcolor=refcolor,citecolor=refcolor,urlcolor=refcolor]{hyperref}
\hypersetup{pdfauthor={MoZiling8},pdftitle={Multiplication ranks in vertex cover Artinian algebras and a Lefschetz classification of connected graphs}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Ac}{A_c(G)}
\newcommand{\U}{U_{ij}}
\newcommand{\B}{B_V}
\newcommand{\cC}{\mathcal C}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\Cat}{\operatorname{Cat}}
\newcommand{\e}{\varepsilon}
\newcommand{\ArX}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\title{Multiplication ranks in vertex cover Artinian algebras\\ and a Lefschetz classification of connected graphs}
\author{MoZiling8}
\date{December 30, 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $G$ be a finite simple graph on $n$ vertices with at least one edge.
Over a field of characteristic zero we study the quotient by the cover ideal of $G$ and the squares of the variables.
For $0\le i<j\le n-2$, multiplication by the $(j-i)$th power of the sum of the variables has maximal rank unless $i+j=n-1$.
On this line, for connected $G$, the kernel has dimension one if $G$ is bipartite and both color classes have more than $i$ vertices, and is zero otherwise.
In the one-dimensional case the map fails to have maximal rank exactly when $i\ge 2$ or $G$ contains a cycle.
This classifies both Lefschetz properties for connected graphs.
For arbitrary graphs we determine the ranks by a system of linear equations indexed by component data.
We also give an exact middle rank formula for graphs with a perfect matching and characterize both properties for Ferrers graphs allowing isolated vertices.
\end{abstract}


\section{Introduction and main results}\label{sec:intro}

Fix a field $K$ of characteristic zero. Let $G=(V,E)$ be a finite simple graph with $|V|=n$ and $E\ne\varnothing$. A vertex cover is a subset $C$ of $V$ meeting every edge. Write $x_S=\prod_{v\in S}x_v$ and set
\[
 B_X=K[x_v:v\in X]/(x_v^2:v\in X),\qquad
 A=\Ac=\B/(x_C:C\text{ is a vertex cover}).
\]
Using only inclusion-minimal covers gives the same ideal. The monomial basis of $A_i$ is indexed by the $i$-sets disjoint from at least one edge. If $s_k$ counts independent $k$-sets, complementation gives
\begin{equation}\label{eq:h}
 h_i=\dim_K A_i=\binom ni-s_{n-i}\qquad(0\le i\le n).
\end{equation}
The top nonzero degree is $n-2$.

For $\ell\in A_1$ we say that multiplication by $\ell^{j-i}$ from $A_i$ to $A_j$ has maximal rank if its rank is $\min(h_i,h_j)$. The weak Lefschetz property (WLP) requires one $\ell$ giving maximal rank for every $j=i+1$, and the strong Lefschetz property (SLP) requires this for every $i<j$. Put
\[
 L=\sum_{v\in V} x_v,\qquad \U:A_i\longrightarrow A_j,\quad f\longmapsto L^{j-i}f.
\]
The same $L$ attains the largest possible rank for each pair. Indeed, any larger nonzero minor for some $\ell$ gives a nonzero polynomial in the coefficients of a lift of $\ell$ to $(\B)_1$. Multiplying by the product of the coefficients still gives a nonzero polynomial. Over the infinite field $K$ it is nonzero somewhere, contradicting invariance of the defining ideal under diagonal rescaling by nonzero scalars. Coefficients of variables killed in $A$ can be chosen arbitrarily in the lift. This convention gives both properties for $K_2$, where $A=K$ and every target of positive degree vanishes.

Chau, Hoa and Uyen \cite[Question 1.1]{CHU} ask which graphs have these properties and in what degrees maximal rank fails. They establish WLP when the minimum size of a vertex cover exceeds $n/2$ and treat several boundary cases and families. We answer these questions for all connected graphs. We restrict attention to
\[
                     0\le i<j\le n-2
\]
and call $i+j=n-1$ the \emph{critical line}. For connected bipartite $G$, order the two color classes so that their sizes satisfy $a\le b$, breaking ties arbitrarily.

\begin{theorem}[Ranks and degrees of failure]\label{thm:main}
For any $G$, $\U$ is injective when $i+j\le n-2$ and surjective when $i+j\ge n$. For connected $G$, on the critical line we have
\begin{equation}\label{eq:main}
 \dim\ker\U=
 \begin{cases}
 1 & \text{if $G$ is bipartite and $i<a$,}\\
 0 & \text{otherwise.}
 \end{cases}
\end{equation}
For connected $G$, failure of maximal rank is equivalent to the conjunction
\[
 i+j=n-1,\quad G\text{ bipartite},\quad 1\le i<a,\quad
 (i\ge2\ \text{or $G$ contains a cycle}).
\]
In each such case the rank is $\min(h_i,h_j)-1$.
\end{theorem}
\begin{cor}[Connected graphs]\label{cor:classification}
For connected $G$, $\Ac$ has SLP if and only if $G$ is nonbipartite or a tree whose smaller color class has at most two vertices.
It fails WLP if and only if $G\cong C_4$ or $G$ is bipartite on at least six vertices with color classes of equal size.
\end{cor}
\begin{cor}\label{cor:odd}
If $G$ has odd order, $\Ac$ has WLP, without any connectivity assumption.
\end{cor}
\begin{proof}
For consecutive degrees $i+j$ is odd, whereas $n-1$ is even.
\end{proof}

\paragraph{Related work and method.}
For \eqref{eq:h} and the test by $L$, see \cite[Theorem 2.2 and Proposition 2.12]{CHU}. For square-zero quotients associated with simplicial complexes, Dao and Nair \cite[Theorem 3.3]{DN} study the map from degree one to degree two. Holleben \cite[Theorem 24]{Hol} characterizes WLP in each degree via the analytic spread of incidence ideals. Here the complex is the Alexander dual of the independence complex, with facets $V\setminus e$ for $e\in E$. The low-degree injection follows the argument for pure monomial systems in \cite[proof of Theorem 6.2]{Hausel}. On the critical line we determine how the kernels on different facets fit together and use the transpose to detect surjectivity. Section~\ref{sec:components} gives the general rank formula. Sections~\ref{sec:matching} and~\ref{sec:ferrers} treat perfect matchings and Ferrers graphs.

\section{Boolean multiplication and the critical line}\label{sec:local}

For an $N$-set $X$, put $L_X=\sum_{v\in X}x_v$. On multilinear representatives in $B_X$ define
\[
 D_X x_S=\sum_{v\in S} x_{S\setminus\{v\}}.
\]
We suppress the subscript when it is clear. A multilinear polynomial $g$ is \emph{harmonic} if $Dg=0$, as in \cite[Section 3]{FM}. On representatives $D$ is the sum of ordinary partial derivatives. We do not use it as a derivation on the quotient ring.

\begin{lemma}[Boolean multiplication]\label{lem:boolean}
Let $0\le i<j\le N$. In $B_X$, multiplication by $L_X^{j-i}$ from degree $i$ to degree $j$ is injective if $i+j\le N$ and surjective if $i+j\ge N$. If $i+j=N+1$, its kernel equals $\ker(D_X|_{(B_X)_i})$.
\end{lemma}
\begin{proof}
The rank statements are classical results on inclusion matrices \cite{Gottlieb,GPS}. We give an inclusion-exclusion proof to identify the kernel as well. Divide the matrix by $(j-i)!$ and index the rows by complements $T$ of target monomials, so $|T|=q=N-j$. For $f=\sum_{|S|=i} f_S x_S$ write
\[
 F(R)=\sum_{S\cap R=\varnothing}f_S,\qquad H(R)=\sum_{S\supseteq R}f_S.
\]
If the image vanishes then $F(T)=0$ for every $q$-set. For $|R|\le q$ we have
\[
 0=\sum_{\substack{T\supseteq R\\ |T|=q}}F(T)
   =\binom{N-i-|R|}{q-|R|}F(R).
\]
The binomial coefficient is nonzero. By inclusion-exclusion and inversion,
\[
 F(R)=\sum_{P\subseteq R}(-1)^{|P|}H(P),\qquad H(R)=\sum_{P\subseteq R}(-1)^{|P|}F(P).
\]
Thus $H(R)=0$ for $|R|\le q$. If $q\ge i$, this gives $f_S=H(S)=0$. Taking complements and transposing gives the matrix from degree $N-j$ to $N-i$. For $i+j\ge N$ the latter map is injective, proving surjectivity of the original map.

For $q=i-1$, the $H(R)$ with $|R|=i-1$ are the coefficients of $Df$. Conversely if $Df=0$, then for $|P|<i$,
\[
 0=\sum_{R\supseteq P,\, |R|=i-1} H(R)=(i-|P|)H(P).
\]
Inclusion-exclusion now gives $F(T)=0$ for every $q$-set.
\end{proof}

For an edge $e$, set both its variables to zero to obtain $r_e:A\to B_{V\setminus e}$. This is well defined because every cover meets $e$. Each noncover monomial survives in at least one restriction, and distinct surviving monomials stay distinct. Thus the restrictions are jointly injective. They send $L$ to the corresponding sums of variables. For $i+j\le n-2$, apply Lemma~\ref{lem:boolean} on every $B_{V\setminus e}$ to obtain injectivity of $\U$. For $i+j\ge n$, surjectivity descends from $\B$ to the quotient. This proves the first part of Theorem~\ref{thm:main}.

\begin{prop}[Critical kernel and cokernel]\label{prop:duality}
Suppose $i+j=n-1$ and $0\le i<j\le n-2$, so $1\le i\le\lfloor(n-2)/2\rfloor$.
The kernel of $\U$ is naturally isomorphic to the space of families $(f_e)_{e\in E}$ satisfying
\begin{equation}\label{eq:compat}
 f_e\in (B_{V\setminus e})_i,\quad Df_e=0,\quad
 f_e|_{V\setminus(e\cup d)}=f_d|_{V\setminus(e\cup d)}\quad(e,d\in E).
\end{equation}
The dual of the cokernel is isomorphic to
\begin{equation}\label{eq:coker}
 \left\{g\in(\B)_{i+1}: Dg=0,\quad [x_S]g=0\ \text{for every independent set $S$}\right\}.
\end{equation}
\end{prop}
\begin{proof}
Set $f_e=r_e f$. Since $i+j=(n-2)+1$, joint injectivity and Lemma~\ref{lem:boolean} give the local kernel conditions. Conversely for a noncover $i$-set $S$, choose any edge $e$ disjoint from $S$ and take $[x_S]f=[x_S]f_e$. The last equality in \eqref{eq:compat} makes this independent of the choice and recovers a unique kernel vector.

Let $x_S^*$ denote the dual basis vector of $x_S\in A_k$. Complementation defines an injection
\[
 \iota_k:A_k^*\to (\B)_{n-k},\qquad x_S^*\longmapsto x_{V\setminus S}.
\]
Its image is spanned by monomials whose supports contain an edge. For $|S|=i$ and $|T|=j$, the condition $S\subseteq T$ is equivalent to $V\setminus T\subseteq V\setminus S$. Both matrix entries are $(j-i)!$ in this case and zero otherwise. Thus $\U^*$ is the restriction of multiplication in $\B$ from degree $n-j$ to degree $n-i$ to the indicated subspaces. Supersets of sets containing an edge still contain an edge, so no projection of the output is needed. Now $n-j=i+1$ and $(n-j)+(n-i)=n+1$. Apply Lemma~\ref{lem:boolean} and $(\coker\U)^*\cong\ker\U^*$ to obtain \eqref{eq:coker}.
\end{proof}

\section{Transport of harmonic polynomials}\label{sec:symmetry}

Fix a family satisfying \eqref{eq:compat}. We also use vertex letters for variables and write $uv$ for the edge $\{u,v\}$. Restriction to a subset of variables sets all other variables to zero.

\begin{lemma}[Relabeling and common neighbors]\label{lem:neighbor}
For distinct adjacent edges $uv,vw$, relabeling $w$ as $u$ in $f_{uv}$ gives $f_{vw}$.
If distinct vertices $x,y$ have a common neighbor $z$ and $x,y\notin e$, then $f_e$ is invariant under $(x\ y)$.
\end{lemma}
\begin{proof}
If the difference of two harmonic polynomials is $zh$ with $h$ independent of $z$, then $D(zh)=h+zDh=0$, so $h=0$. Thus restriction away from any one variable determines a harmonic polynomial uniquely. After relabeling, the two polynomials for the adjacent edges agree at $u=0$, proving the first assertion.

Compare terms of $f_e$ not involving $z$. If a monomial contains $x$ but not $y$, read its coefficient in $f_{yz}$ by compatibility. After interchanging $x$ and $y$, read the new coefficient in $f_{xz}$. These coefficients agree by the first assertion. Terms containing both or neither are fixed. This suffices if $z\in e$. Otherwise the two polynomials before and after the interchange are harmonic and agree at $z=0$, so uniqueness gives equality.
\end{proof}

\begin{lemma}[An edge outside a component]\label{lem:walk}
Let $H$ be a component containing an edge, and let $e$ belong to a different component. If $H$ is bipartite, $f_e$ is symmetric within each color class of $H$. Otherwise it is symmetric in all variables of $H$.
\end{lemma}
\begin{proof}
Make a simple graph $Q$ on $V(H)$ by joining distinct vertices with a common neighbor in $H$. By Lemma~\ref{lem:neighbor}, every edge transposition of $Q$ fixes $f_e$.

Suppose $v_0=x,v_1,\ldots,v_{2r}=y$ is an even walk in $H$ with $x\ne y$. In $v_0,v_2,\ldots,v_{2r}$, consecutive vertices either coincide or have the intervening odd-indexed vertex as a common neighbor. Compress consecutive repetitions to obtain a walk in $Q$. Now, in $Q$, erase closed subwalks between repeated vertices until a simple path $w_0=x,\ldots,w_s=y$ remains. For $\sigma_k=(w_{k-1}\ w_k)$,
\begin{equation}\label{eq:walk}
 (x\ y)=\sigma_1\cdots\sigma_{s-1}\,\sigma_s\,\sigma_{s-1}\cdots\sigma_1.
\end{equation}
The expression conjugates the last edge transposition, with empty products interpreted as the identity for $s=1$. Each factor fixes $f_e$.

In the bipartite case there is an even path between any two vertices of the same color. In the nonbipartite case any odd path can be preceded by a walk from its starting vertex to an odd cycle, once around the cycle and back along the same route, producing an even walk.
\end{proof}

\begin{lemma}[An edge inside a tree]\label{lem:tree}
Let $T$ be a tree with at least one edge and color classes $X,Y$. Allow an additional set $Z$ of external variables. Impose \eqref{eq:compat} only for edges of $T$, retaining $Z$ in each local polynomial and including $Z$ in $D$. Then each $f_e$ is symmetric separately in the remaining variables of $X$ and of $Y$.
\end{lemma}
\begin{proof}
We prove symmetry for $X$. Any two tree edges can be joined by a chain of adjacent edges. Relabeling along this chain preserves colors, so symmetry at a single edge suffices. Induct on the number of tree vertices. For $|X|\le2$ at most one vertex of $X$ remains outside each edge. Assume $|X|\ge3$.

If $Y$ has a leaf, prune it and put it in $Z$. The remaining edges have the same polynomials, operator $D$ and overlap equations. Apply induction and transport symmetry back to the pruned edge.

Suppose all leaves are in $X$ and $|X|\ge4$. Pick distinct leaves $p,q$ and an edge $e$ missing both, possible since there are at least four edges. Prune $p$ and $q$ in two separate applications of induction, each time making the pruned vertex external. For $R=X\setminus e$, the polynomial $f_e$ is symmetric on both $R\setminus\{p\}$ and $R\setminus\{q\}$. The sets cover $R$ and intersect, so their internal transpositions generate all permutations of $R$.

Finally let $|X|=3$ with all leaves in $X$. Each vertex of $Y$ has degree at least two, whence $2|Y|\le |Y|+2$. For $|Y|=1$ the tree is a star and Lemma~\ref{lem:neighbor} applies. For $|Y|=2$ both degrees in $Y$ are two, giving the path $1-2-3-4-5$ with $X=\{1,3,5\}$. Relabeling along $12,23,34,45$ sends the variables in their original order through
\[
 (3,4,5)\longmapsto(1,4,5)\longmapsto(1,2,5)\longmapsto(1,2,3).
\]
The overlap at the first and last edges consists of $3$ and $Z$. Thus in $f_{12}$ the coefficients of $x_3x_S$ and $x_5x_S$ agree for each $S\subseteq Z$. Setting $x_4=0$ gives invariance under $(3\ 5)$, and harmonic uniqueness restores $x_4$. Keeping pruned leaves as external variables throughout is essential since simply setting them to zero need not preserve harmonicity.
\end{proof}

\begin{prop}[Symmetry inside a component]\label{prop:sym}
Suppose $e$ belongs to a component $H$. If $H$ is bipartite, $f_e$ is symmetric within each remaining color class. Otherwise $f_e$ is symmetric on $V(H)\setminus e$.
\end{prop}
\begin{proof}
Apply Lemma~\ref{lem:tree} to a spanning tree with the other components external. If $H$ is bipartite, transport along adjacent edges gives the conclusion for nontree edges as well.

If $H$ contains an odd cycle $1,2,\ldots,\ell,1$ of length $\ell\ge5$, choose a spanning tree containing the path $1-2-\cdots-\ell$. At $12$ we have symmetry within the two remaining tree colors. Move the edge successively around the cycle through $23,34,\ldots,\{\ell,1\},12$. The resulting permutation on the remaining cycle variables is
\[
 3\longmapsto\ell-1,\qquad 4\longmapsto\ell,\qquad
 p\longmapsto p-2\quad(5\le p\le\ell).
\]
Indeed $3,4$ become $1,2$ in the first two steps and then $\ell-1,\ell$ in the last two. Off-cycle variables are fixed. Returning to the same edge leaves $f_{12}$ invariant. Conjugating the same-color transposition $(3\ 5)$ gives the cross-color transposition $(\ell-1\ \ 3)$.

In the remaining nonbipartite case there is a triangle $uwv$. For a three-vertex component only one variable of $H$ remains. Otherwise label the triangle so that $uz$ is an edge to a vertex outside it. Extend $z-u-w-v$ to a spanning tree. At $uw$, the vertices $v,z$ have opposite tree colors and share the neighbor $u$ in $H$, so they can be interchanged. In both cycle cases the within-color permutations and one cross-color transposition generate the full symmetric group. Transport gives the result at every edge of $H$.
\end{proof}

\section{The critical kernel and cokernel for connected graphs}\label{sec:connected}

Assume in this section that $G$ is connected and $i+j=n-1$, with $i<j\le n-2$. Thus $1\le i\le(n-2)/2$.

\begin{prop}\label{prop:k}
The kernel dimension is given by \eqref{eq:main}.
\end{prop}
\begin{proof}
Fix an edge $e$. Lemma~\ref{lem:neighbor} shows that $f_e$ determines the entire family. By Proposition~\ref{prop:sym}, its coefficients depend only on the counts of the two colors in a monomial for bipartite $G$, and only on the total degree otherwise. Conversely any harmonic polynomial at $e$ with these symmetries extends by the same count rule to every edge. The available group sizes are the same at each edge, so the resulting polynomials are harmonic and agree on overlaps. By Proposition~\ref{prop:duality} the kernel identifies with this invariant harmonic space at $e$.

Write $N=n-2$, $B'=B_{V\setminus e}$ and let $\Gamma$ be the product of the two symmetric groups on the remaining color classes, or the full symmetric group on the $N$ vertices in the nonbipartite case. The map $D:B'_i\to B'_{i-1}$ is onto since its transpose is injective by Lemma~\ref{lem:boolean}. It commutes with $\Gamma$. Averaging any preimage of an invariant vector over $\Gamma$ gives an invariant preimage. Hence
\[
 \dim\ker\U=\dim (B'_i)^\Gamma-\dim (B'_{i-1})^\Gamma.
\]
These dimensions count monomial orbits. Both equal one in the nonbipartite case. In the bipartite case put $P_d(z)=1+z+\cdots+z^d$. The orbit counts have generating function $P_{a-1}(z)P_{b-1}(z)$. Since $i\le b-1$, their difference is $\min(i+1,a)-\min(i,a)$, as claimed.
\end{proof}

\begin{remark}[An explicit generator]\label{rem:generator}
For bipartite $G$ with $i<a$, give every noncover $i$-set having $s$ vertices of the first color the coefficient
\begin{equation}\label{eq:generator}
 c_s=(-1)^s\frac{\binom{b-i+s-1}{s}}{\binom{a-1}{s}},\qquad 0\le s\le i.
\end{equation}
At each edge the coefficient in $Df_e$ for an $(i-1)$-set with first count $s$ is $(a-1-s)c_{s+1}+(b-i+s)c_s=0$ by consecutive binomial ratios. Since $i\le b-1$, we can take $s=0$ outside the edge, where $c_0=1$.
\end{remark}

\begin{lemma}[Six-vertex trees]\label{lem:six}
For a tree with three vertices of each color there exists a nonzero harmonic multilinear cubic in which every monomial with nonzero coefficient contains a tree edge.
\end{lemma}
\begin{proof}
Each side has degree sum five and degree sequence $(3,1,1)$ or $(2,2,1)$. Equal sequences give a six-vertex path or two adjacent centers with two leaves each. Both contain vertex-disjoint three-vertex paths $x-u-x'$ and $y-v-y'$. Take
\[
 P=(u-v)(x-x')(y-y').
\]
Each term contains a center and one of its neighbors. The three factors have disjoint variables and are killed by $D$, so $DP=0$.

For unequal sequences the vertex $c$ of degree three meets every vertex on the other side, two of which have degree two and each carry a leaf. With edges $ac,bc,bd,ce,ef$ take
\begin{equation}\label{eq:six}
 P=(a-b)(c-e)(d-f)+(a-f)(b-e)(c-d).
\end{equation}
Each product is harmonic. The only edge-free monomial appearing in the two expansions is $ade$, with coefficients $-1$ and $1$ that cancel. The coefficient of $acd$ is $1$, so $P\ne0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:classification}]
We need only treat a nonzero critical kernel, so $G$ is bipartite and $i<a$. Failure of maximal rank is then equivalent to a nonzero cokernel.

If $i=1$, a quadratic in \eqref{eq:coker} assigns weights to edges, with incident weights summing to zero at every vertex. In a tree the equation at a leaf forces its edge weight to vanish, and pruning successively gives zero throughout. If there is a cycle, it is even, so alternating weights $1,-1$ around it and zero elsewhere give a nonzero harmonic polynomial.

Suppose $i\ge2$. Each side has at least three vertices. In a spanning tree repeatedly remove a leaf from the larger side, choosing either side in a tie above three. For current sizes $a',b'$ the larger side has mean degree $(a'+b'-1)/\max(a',b')<2$, so such a leaf exists. Stop with three vertices on each side and take $P$ from Lemma~\ref{lem:six}. Since $n\ge2i+2$, we can choose $2(i-2)$ additional distinct vertices and pair them as $(u_t,v_t)$. Then
\[
 g=P\prod_{t=1}^{i-2}(x_{u_t}-x_{v_t})
\]
is nonzero and multilinear of degree $i+1$. Disjointness of variables and the ordinary product rule give $Dg=0$. Every term contains a tree edge, so \eqref{eq:coker} gives a nonzero cokernel. This proves the failure criterion. When failure occurs, the kernel has dimension one and $h_j\ge h_i$, so the defect is one.

A connected bipartite graph with a cycle fails SLP at $i=1$. For a tree an admissible $2\le i<a$ exists precisely for $a\ge3$. For WLP the only possible critical pair has $n=2m$, $i=m-1$ and $j=m$. Here $i<a$ is equivalent to $a=b=m$. This gives failure for $m\ge3$. For $m=2$ only $C_4$ fails, and for $m=1$ there is no admissible critical pair.
\end{proof}

\begin{remark}
Both $P_4$ and $C_4$ have a one-dimensional kernel from degree one to degree two. The dimensions are $4,3$ for the former and $4,4$ for the latter. Both maps have rank three, so only the former is onto. A kernel test alone cannot distinguish their WLP behavior.
\end{remark}

\begin{example}[One edge changes every degree of failure]\label{ex:star}
Attach $m-1$ leaves to each of two adjacent centers $u,v$, with $m\ge4$, to form a double star $T$. Its minimum cover size is two and it has no perfect matching. Both colors have size $m$, so the pairs of failure are precisely $(i,2m-1-i)$ for $2\le i\le m-1$. Joining two leaves $p,q$ of the same center creates a triangle and hence gives SLP. The new graph has the cover $\{u,v,p\}$. A two-element cover of the original tree must contain both centers because each has at least three leaves, so it cannot cover $pq$. Both minimum cover sizes are therefore below $m$.
\end{example}

\newcommand{\whitevertex}[2]{\put(#1,#2){\color{white}\circle*{7}}\put(#1,#2){\circle{7}}}
\newcommand{\blackvertex}[2]{\put(#1,#2){\circle*{7}}}
\newcommand{\doublestar}[1]{%
 \begin{picture}(178,90)
 \put(24,45){\line(1,0){130}}
 \put(24,75){\line(4,-3){40}}\put(24,15){\line(4,3){40}}
 \put(114,45){\line(4,3){40}}\put(114,45){\line(4,-3){40}}
 \ifnum#1=1\relax\put(24,45){\line(0,1){30}}\fi
 \blackvertex{24}{75}\blackvertex{24}{45}\blackvertex{24}{15}
 \whitevertex{64}{45}\blackvertex{114}{45}
 \whitevertex{154}{75}\whitevertex{154}{45}\whitevertex{154}{15}
 \put(11,75){\makebox(0,0){$p$}}\put(11,45){\makebox(0,0){$q$}}
 \put(64,57){\makebox(0,0){$u$}}\put(114,57){\makebox(0,0){$v$}}
 \put(89,9){\makebox(0,0){\ifnum#1=1\relax (b) $T+pq$\else (a) $T$\fi}}
 \end{picture}}
\begin{figure}[ht]
\centering\small
\setlength{\unitlength}{0.91pt}
\doublestar{0}\qquad\doublestar{1}
\caption{The two graphs for $m=4$. Vertex shading records the colors of the original tree. The map $3\to4$ has rank $49$ between dimensions $50$ and $53$ in (a), and rank $54$ between dimensions $54$ and $60$ in (b).}\label{fig:star}
\end{figure}
For $m=4$ a three-element cover of $T$ must include both centers, giving six choices. Of the four-element covers, fifteen include both centers and two include one center and all leaves of the other. After adding $pq$ there are two three-element covers. Among four-element covers, $\binom62-\binom42=9$ contain both centers and one contains just one center. This also verifies the dimensions in Figure~\ref{fig:star}.

\section{Component equations and ranks for arbitrary graphs}\label{sec:components}

In a disconnected graph transport within one component may leave coefficients seen at other components undetermined. To reduce \eqref{eq:compat}, split each nontrivial bipartite component into its two color classes, take each nonbipartite component as one group and place every isolated vertex in a group of its own. Fix an order on these groups and write $d=(d_1,\ldots,d_r)$ for their sizes. For every component $H$ with an edge, let $l^H$ be the vector of sizes after deleting the endpoints of one edge of $H$. Subtract one from each of its two groups if $H$ is bipartite and two from its single group otherwise. This is independent of the edge.

For nonnegative integer vectors let $|u|=\sum_t u_t$ and compare vectors coordinatewise. Fix $1\le i\le\lfloor(n-2)/2\rfloor$. Introduce one unknown $z_u$ for each index satisfying
\[
 |u|=i,\qquad 0\le u\le l^H\quad\text{for at least one component $H$ with an edge}.
\]
For each such component $H$ and every $v$ with $|v|=i-1$ and $0\le v\le l^H$, impose
\begin{equation}\label{eq:components}
 \sum_{t:v_t<l^H_t}(l^H_t-v_t)z_{v+\e_t}=0,
\end{equation}
where $\e_t$ denotes the $t$th standard unit vector. Let $k_i$ be the dimension of the solution space.

\begin{theorem}[Rank formula]\label{thm:components}
For $0\le i<j\le n-2$ we have
\begin{equation}\label{eq:rank}
 \rk\U=
 \begin{cases}
 h_i & i+j\le n-2,\\
 h_i-k_i & i+j=n-1,\\
 h_j & i+j\ge n.
 \end{cases}
\end{equation}
Thus failure on the critical line is equivalent to $k_i>0$ and $h_j-h_i+k_i>0$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:walk} and Proposition~\ref{prop:sym}, coefficients in each $f_e$ depend only on the group counts $u$. Within one component, relabeling along adjacent edges preserves $u$, giving the same coefficient throughout.

For edges $e,d$ in distinct components $H,H'$, an index $u$ bounded by both $l^H$ and $l^{H'}$ can be realized by a set missing both edges, since the two deletions affect disjoint groups. This common monomial equates the coefficients. Thus a single $z_u$ suffices. Conversely this assignment automatically satisfies the overlaps and every admissible $u$ occurs outside some edge.

Outside an edge in $H$, a monomial with counts $v$ extends in $l^H_t-v_t$ ways by a vertex of group $t$. Its coefficient in $Df_e$ is the left hand side of \eqref{eq:components}. Proposition~\ref{prop:duality} gives $k_i=\dim\ker\U$. Off the line use Theorem~\ref{thm:main}.
\end{proof}

\begin{remark}
Only component types and group sizes enter $k_i$, whereas the rank also uses the independent set counts in \eqref{eq:h}. The system is finite and can still be large. Isolated vertices matter. For $K_4$ and two isolated vertices we have $d=(4,1,1)$ and $l^H=(2,1,1)$. At $i=2$ there are four unknowns and three independent equations
\[
 z_{200}+z_{110}+z_{101}=0,\qquad
 2z_{110}+z_{011}=0,\qquad 2z_{101}+z_{011}=0.
\]
Thus $k_2=1$. With $h_2=15$ and $h_3=16$, the rank from degree two to three is $14$. This nonbipartite graph illustrates the role of connectivity in the classification.
\end{remark}

\section{Perfect matchings and the middle map}\label{sec:matching}

Suppose $n=2m$ and $G$ has a perfect matching. Connectivity is unnecessary. Let $\cC$ be the family of covers of size $m$, write $c=|\cC|$, and let $p$ count unordered complementary pairs $\{C,V\setminus C\}$ in $\cC$. Put $\Cat_m=\binom{2m}{m}/(m+1)$.

\begin{theorem}\label{thm:match}
For the middle map $U=U_{m-1,m}$,
\begin{equation}\label{eq:match}
 \dim\ker U=p,\qquad \dim\coker U=\Cat_m-c+p.
\end{equation}
If $m\ge3$, then $\Ac$ has WLP if and only if $G$ is nonbipartite.
\end{theorem}
\begin{proof}
A cover meets every matching edge. Thus $A_{m-1}=(\B)_{m-1}$ and $A_m$ is obtained by deleting the $\cC$ coordinates from $(\B)_m$. Multiplication by $L$ gives an injection $U^0:(\B)_{m-1}\to(\B)_m$. Identifying monomial bases with their dual bases, put
\[
 M=\ker (U^0)^*=\ker(D|_{(\B)_m}),\qquad
 \dim M=\binom{2m}{m}-\binom{2m}{m-1}=\Cat_m.
\]
Let $r$ be the rank of coordinate restriction $M\to K^{\cC}$. Its kernel identifies with $\ker U^*$, giving cokernel dimension $\Cat_m-r$ and hence kernel dimension $c-r$ for $U$.

For $f\in M$ the sums $H(P)$ in the proof of Lemma~\ref{lem:boolean} vanish for $|P|<m$. For any $m$-set $S$, inclusion-exclusion gives
\[
 f_{V\setminus S}=F(S)=(-1)^m H(S)=(-1)^m f_S.
\]
Thus $r\le c-p$. Fix $C\in\cC$ and label the matching edges $\{a_j,b_j\}$ with $a_j\in C$. Put $b_{m+1}=b_1$ and form
\begin{equation}\label{eq:shift}
 w_C=\prod_{j=1}^m (x_{a_j}-x_{b_{j+1}})\in M.
\end{equation}
The factors are harmonic on disjoint variables. If $C'\in\cC$ occurs in $w_C$, then $C'$ chooses one vertex from every pair $a_j,b_j$ and one from every pair $a_j,b_{j+1}$. Thus $b_j\in C'$ exactly when $b_{j+1}\in C'$. Going around the cycle gives $C'=C$ or $V\setminus C$. The coefficient at $C$ is one. Choosing one $w_C$ per complement class meeting $\cC$ gives disjoint nonempty supports after restriction, so $r=c-p$.

For $m\ge3$ we have $c-p\le2^{m-1}<\Cat_m$. The first inequality pairs the $2^m$ choices of one endpoint per matching edge by complementation. The second follows from $\Cat_3=5$ and $\Cat_{m+1}/\Cat_m=2(2m+1)/(m+2)>2$ for $m\ge3$. Thus the cokernel is nonzero. Complementary covers are both independent, and the two sides of any bipartition have equal size by the matching. Hence $p>0$ exactly for bipartite graphs. All other consecutive maps have maximal rank by Theorem~\ref{thm:main}.
\end{proof}

For bipartite $G$ with $b$ components, $p=2^{b-1}$ by independent color swaps modulo global interchange. Formula~\eqref{eq:match} includes $m=1$, where the target vanishes and the kernel has dimension one. For $m=2$ the cokernel test is essential. Two disjoint edges give $c=4$, $p=2$ and a surjective middle map.

Minimum cover size $m$ alone does not suffice. A triangle with one isolated vertex has $n=4$, minimum cover size two and $p=0$. Yet the matrix from degree one to degree two has the identity on the three triangle columns and an all-ones column for the isolated vertex. Its kernel has dimension one.

\section{Ferrers graphs with isolated vertices}\label{sec:ferrers}

We use the explicit hypotheses in \cite[Theorem 5.3]{CHU}. The graph $G$ is bipartite and its complement is chordal, meaning that the complement has no induced cycle of length at least four. Then $G$ has no induced pair of disjoint edges, since these would give an induced four-cycle in the complement. Thus $G$ has exactly one component $H$ containing edges. Write $a\le b$ for its color class sizes and $t$ for the number of isolated vertices, so $n=a+b+t$.

\begin{theorem}\label{thm:ferrers}
Let $\mathcal F$ denote the condition that $H$ has a cycle or $a\ge3$. Then
\begin{align*}
 A\text{ fails SLP}&\iff \mathcal F,\\
 A\text{ fails WLP}&\iff \mathcal F\ \text{holds},\quad n=2m,\quad b\le m.
\end{align*}
\end{theorem}
\begin{proof}
There is just one component with edges. As in Proposition~\ref{prop:k}, permute the remaining vertices within each color class and keep each isolate separate. Every invariant harmonic polynomial extends by the group counts to all edges. Hence on the critical line,
\begin{equation}\label{eq:onecomp}
 k_i=[z^i]\,(1-z)P_{a-1}(z)P_{b-1}(z)(1+z)^t.
\end{equation}
This works for any graph with just one nontrivial component that is bipartite. For $n=2m\ge4$ set $i=m-1$. In the geometric sum identity
\[
 P_{a-1}(z)P_{b-1}(z)=\sum_{r=0}^{a-1}z^r P_{a+b-2-2r}(z),
\]
put $d=a+b-2-2r$. The term indexed by $r$ contributes to $k_{m-1}$ the quantity
\[
 \binom{t}{(t+d)/2}-\binom{t}{(t-d)/2-1}
 =\binom{t}{(t-d)/2}-\binom{t}{(t-d)/2-1}.
\]
Here $t,d$ have the same parity and out-of-range binomial coefficients vanish. By symmetry and strict increase up to the middle of a binomial row, this difference is nonnegative and is positive exactly for $d\le t$. The smallest $d$ is $b-a$. Thus the middle kernel is nonzero exactly when $b-a\le t$, equivalently $b\le m$.

If $H$ contains a cycle, it contains a four-cycle. Otherwise a shortest cycle would be chordless of length at least six, and vertices $1,2,4,5$ in cyclic order would induce two disjoint edges. Alternating edge weights on a four-cycle give a harmonic quadratic. Since $n-4\ge2(i-1)$, multiplying by differences from $i-1$ disjoint pairs outside the cycle gives a nonzero element of \eqref{eq:coker} for every admissible $i$. For a tree $H$ with $a\ge3$ the six-vertex construction of Section~\ref{sec:connected} still applies for $i\ge2$. In the cycle and tree cases there is already a nonzero kernel at $i=1$ and $i=2$, respectively. Indeed the local harmonic family on $H$ in that degree is still compatible and harmonic when independent of the isolated variables. Thus $\mathcal F$ implies failure of SLP. For the tree case with $a\ge3$ and even $n$, the middle index satisfies $m-1\ge2$, so the cokernel witness also works there.

If $\mathcal F$ fails, $H$ is a tree with $a\le2$. Its diameter is at most three, since the first and last edges of a five-vertex path in a tree induce two disjoint edges. Hence $H$ is a star or double star. In a double star each center has as many leaves as the size of the opposite color class minus one. We can therefore choose a vertex $u$ whose deletion leaves at most one edge. For $g$ in \eqref{eq:coker} write $g=g_0+x_u g_1$ with $g_0,g_1$ independent of $x_u$. Then $g_1=-Dg_0$ and $D^2g_0=0$. If no edge remains, $g_0=0$. If only $vw$ remains, write $g_0=x_vx_wh$ with $h$ independent of $x_v,x_w$. The part of $D^2g_0$ free of both variables is $2h$, so again $g_0=0$. Thus $g=0$ and all critical maps are onto. Corollary~\ref{cor:odd} and the direct check for $K_2$ complete the proof.
\end{proof}

\begin{example}
The graph $K_{2,4}$ has a cycle and larger color class size four. It has WLP. Adding two isolates preserves the Ferrers hypotheses since this adds two universal vertices to the complement. Now $n=8$ and $b=m=4$, so the middle map from degree three to degree four fails maximal rank. Even for even orders one cannot discard isolates before testing WLP.
\end{example}

\section{Comparison with earlier criteria}\label{sec:bounds}

\subsection{Degree one to the top and balanced bipartite graphs}

For $n\ge4$, let $N$ be the unsigned incidence matrix with edges as rows and vertices as columns, and let $J$ be the $n$ by $n$ all-ones matrix. Indexing target monomials of $U_{1,n-2}$ by their complementary edges and restoring zero columns for variables killed by the ideal gives the matrix
\[
 (n-3)!\,N(J/2-I).
\]
Indeed each row of $N$ has exactly two ones and multiplication by the right factor gives the indicator of the nonendpoints. This factor is invertible. Thus the rank is $n$ minus the number of bipartite components, counting isolates. In fact $Nz=0$ requires opposite values at the endpoints of every edge, giving one free value per bipartite component and zero on nonbipartite components. See also \cite[Proposition 12]{Hol}.

For a balanced bipartition of size $m+m$, \cite[Lemma 3.12]{CHU} gives a vector in degree $m-1$ whose image is supported on the two color monomials, both covers. Its coefficients are nonzero on all $(m-1)$-sets, and one can choose $m-1$ vertices outside any edge. Hence the vector gives a nonzero kernel element in the quotient even without a perfect matching. Proposition~\ref{prop:k} also gives an upper bound for connected graphs and treats the entire critical line. The cokernel condition is needed to decide failure.

\subsection{The cover count bound under a perfect matching}

By \cite[Propositions 3.13 and 3.16]{CHU}, a bipartite graph with a perfect matching and $c\le\Cat_m$ fails WLP. In this family the only graphs with $m\ge3$ and $c>\Cat_m$ are
\[
 3K_2,\qquad P_4\sqcup K_2,\qquad 4K_2.
\]
Indeed for $m\ge5$, $c\le2^m<\Cat_m$ by $32<42$ and the consecutive Catalan ratio. For $m=4$ any additional edge excludes four choices of one endpoint per matching edge, giving $c\le12<14$. For $m=3$ each additional edge excludes two choices. Those choices determine the two matching edges on which the endpoints are fixed and which endpoints are fixed, so distinct additional edges exclude distinct pairs of choices. Two additional edges therefore exclude at least three choices and give $c\le5$. The three listed graphs give $c=8,6,16$, respectively. For $4K_2$, Theorem~\ref{thm:match} gives kernel dimension eight, cokernel dimension six and rank $48$.

\subsection{Small Ferrers graphs}

Under its stated hypotheses, Theorem 5.3 of \cite{CHU} lists $K_2,P_4,C_4$ as the even-order Ferrers graphs with WLP. For $C_4$, ordering vertices and adjacent pairs cyclically, the matrix from degree one to degree two is
\[
 \begin{pmatrix}
 1&1&0&0\\0&1&1&0\\0&0&1&1\\1&0&0&1
 \end{pmatrix}.
\]
The leading three-row, three-column minor is one and $(1,-1,1,-1)^{\top}$ is in the kernel. Thus the rank is three and WLP fails, consistently with Theorem 5.2 of the same preprint. Conversely both $K_{1,3}$ and $K_{2,4}$ have complements that are disjoint unions of two cliques, and both have WLP. In the latter example the map from degree two to three has rank $14$ between dimensions $14$ and $16$. The inclusion-minimal covers listed in \cite[Lemma 5.6]{CEM} need not give two complementary minimum covers of equal size. For $K_{2,4}$ the two inclusion-minimal covers have sizes two and four. Theorem~\ref{thm:ferrers} supplies a criterion under the stated hypotheses.

\section{Computational checks}\label{sec:check}

The proofs do not depend on enumeration. To check the degree conventions, isolated vertices and small exceptions, we computed the ranks from the monomial bases. For each $G$, take the $(n-j)$-sets $T$ containing an edge as rows and the noncover $i$-sets $S$ as columns. The entry is one if $S\cap T=\varnothing$ and zero otherwise. This gives the multiplication matrix divided by $(j-i)!$. We used integer elimination for the rational ranks and compared them with Theorems~\ref{thm:main} and~\ref{thm:components} as well as Theorems~\ref{thm:match} and~\ref{thm:ferrers} under their respective hypotheses.

\begin{table}[ht]
\centering\small
\caption{Nonisomorphic simple graphs with an edge. The last two columns count graphs. Every failure of WLP is also a failure of SLP.}
\medskip
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Order & Graphs & Degree pairs & Critical pairs & Fail WLP & Fail SLP\\
\midrule
$2$--$7$ & $1\,245$ & $17\,426$ & $2\,439$ & $20$ & $234$\\
$8$ & $12\,345$ & $259\,245$ & $37\,035$ & $198$ & $1\,318$\\
\midrule
Total & $13\,590$ & $276\,671$ & $39\,474$ & $218$ & $1\,552$\\
\bottomrule
\end{tabular}
\end{table}

We used the NetworkX Graph Atlas \cite{Atlas} through order seven and McKay's list \cite{McKay} at order eight, omitting edgeless graphs. We counted only $0\le i<j\le n-2$. All ranks agreed with the formulas. Of the critical maps, $317$ had positive kernel and were still onto. As a second check, multiplying consecutive matrices gave the same ranks through order seven and on one representative of each of the $66$ component size and type patterns at order eight. Code and reproduction instructions are included in the \href{https://github.com/MoZiling8/vertex-cover-lefschetz/releases/tag/v1.0.0}{versioned companion archive}.

\paragraph{Research and writing.}
MoZiling8 selected the research problem and directed the investigation. OpenAI Codex performed the main mathematical derivations, computational experiments, literature review and manuscript preparation. A separate Codex session checked selected arguments and suggested a clarification concerning even walks before \eqref{eq:walk}. This work has not undergone independent human verification or peer review.

\end{document}